\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[letterpaper,margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\hypersetup{pdftitle={Diagonal reflections and an infrared bound for plaquettes in infinite volume},pdfauthor={Reperta Laboratory, Jehu Lara}}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}

\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\E}{\mathbb E}
\newcommand{\HH}{\mathcal H}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\Var}{Var}
\title{Diagonal reflections and an infrared bound\\ for plaquettes in infinite volume}
\author{Reperta Laboratory \and Jehu Lara}
\date{28 December 2026\\[2pt]{\small Preprint, version 1.0}}
\begin{document}
\maketitle
\begin{abstract}
We consider lattice gauge theory with the Wilson action, gauge group $U(1)$ or $SU(2)$, in every dimension $d\ge3$ and at every coupling $\beta>0$. For every limit of the measures on tori whose sides tend to infinity, we show that the spectral measure of the plaquettes of one orientation is a point mass at zero momentum plus a density of at most $(2\pi)^{-d}C/\max_j\sin^2(q_j/2)$, where $j$ runs over all directions, including those of the plaquette, and $C$ is explicit. For $SU(2)$, $d=4$ and $\beta=2.2$ one can take $C=14.8$. A second bound has $C$ of order $1/\beta^2$, the order that is expected at weak coupling: one can take $C=57/\beta^2$ for $U(1)$ and $C=137/\beta^2$ for $SU(2)$ for all $\beta\ge1$, in every dimension. In our earlier note the constant for the directions of the plaquette grew exponentially in $\beta$, and so does the one that follows from the bounds of Boiko. The proofs have two steps in common. First, every such limit is reflection positive in the diagonal planes $x_i=x_j+c$. For $SU(2)$ in dimensions three and four this is not new: it is proved in unrefereed manuscripts in a repository of Sussman and Alp\"oge, and Goldstein and Guevara proved the analogue for the three-dimensional Villain--Higgs model. We follow the same plan and give a complete proof for the cases above. Second, diagonal reflection positivity implies the inequality $\cosh E+\cos k_i\ge2$ between energy and momentum, which is due to the same manuscripts and to Yates; we give a short proof by functional calculus. The second bound applies the same Gaussian domination to a cubic extension of the plaquette whose radial derivatives vanish on the group. The bound says nothing at zero momentum, it allows a singularity at small momenta, and it does not imply a mass gap. On finite tori with $d\ge4$ the exponential constant remains.
\end{abstract}
\noindent{\small\textbf{MSC 2020:} 81T25, 81T13, 82B20.\quad \textbf{Keywords:} lattice gauge theory; Wilson action; infrared bounds; reflection positivity; diagonal reflections; plaquette correlations.}

\medskip
\noindent\fbox{\parbox{0.965\textwidth}{\small\textbf{How this was written and checked.} The statements, proofs, program and text were produced by AI systems under the direction of the second author. A session of Anthropic Claude wrote the proofs and this text. Two other sessions of the same model read the text and tried to find gaps in the proofs; this is not an independent review. Some of the Lean files come from earlier notes, in which sessions of OpenAI Codex took part. \textbf{No person has checked the proofs.} Theorems \ref{diag}, \ref{cone}, \ref{main} and \ref{order}, and the existence of the limits $\nu$, are proved in Lean 4 with Mathlib, without further assumptions. The first three are stated for continuous local functions, in the form described in the header of \texttt{PA27/D4Target.lean}. Theorem \ref{order}, with $C_2=57$ and $C_2=137$, is stated in \texttt{PA27/D4z.lean} (\texttt{D4Num}). The theorem \texttt{todo\_el\_articulo} of that file collects them all. All $97$ files were compiled from scratch on 28 December 2026; the proof uses only the three standard axioms of Lean. The Lean proof of Theorem \ref{order} differs from Section \ref{secorder} in some steps. The remarks and consequences stated outside these four theorems are not in Lean.}}

\section{Results}
Let $G$ be $U(1)$ or $SU(2)$, regarded as the unit sphere of $\R^N$ with $N=2$ or $N=4$, and write $u\cdot v$ for the scalar product, which is $\operatorname{Re}(u\bar v)$ or $\frac12\Tr(uv^{-1})$. For a plaquette $p$ let $x_p$ be the real part, respectively half the trace, of the product of its four links. On a torus the Wilson measure is $Z^{-1}\exp(\beta\sum_px_p)\prod dU$, with $\beta>0$. Let $\nu$ be a weak limit of these measures along $d$-dimensional tori, $d\ge3$, whose sides all tend to infinity; the sides may be different and may be odd. Then $\nu$ is a Gibbs state, invariant under gauge transformations and under translations.

For a reflection $\theta$ of the lattice that maps a closed half space $A$ to the other one, $\nu$ is \emph{reflection positive} for $\theta$ if $\nu(\overline{\theta F}\,F)\ge0$ for all bounded local functions $F$ of the links in $A$, gauge invariant or not. For $c\in\Z$ let $\theta_{ij}^c$ be the reflection that fixes the plane $x_i=x_j+c$; it exchanges the two directions.

\begin{thm}\label{diag}
$\nu$ is reflection positive for all $\theta^c_{ij}$ with $i\ne j$ and $c\in\Z$.
\end{thm}

For $SU(2)$ and $d=3$ or $d=4$ this theorem, and Theorem \ref{cone} below, are due to manuscripts in the repository of Sussman and Alp\"oge \cite{sa,salp,sacone}; see Section \ref{earlier}. The property is used as a constraint in numerical bounds for Wilson loops \cite{kz1,kz2}. Theorem \ref{diag} says that for $U(1)$ and $SU(2)$, $d\ge3$, it holds in every limit of ordinary tori.

Let $\HH$ be the Hilbert space given by the reflection $x_0\to-x_0$ and the gauge-invariant functions, let $T=e^{-E}$ with $E\in[0,\infty]$ be the transfer matrix, that is, the translation by $e_0$ on $\HH$, and let $e^{ik_i}$ be the unitary translations in the other directions.

\begin{thm}\label{cone}
On the joint spectrum of $E$ and $k$ in $\HH$, either $E=\infty$ or $\cosh E+\cos k_i\ge2$ for every $i\ne0$. The second is the same as $\sinh(E/2)\ge|\sin(k_i/2)|$.
\end{thm}

\begin{thm}\label{main}
Let $\rho$ be the measure on $(-\pi,\pi]^d$ with $\E(x_{\mu\nu}(0)x_{\mu\nu}(y))-(\E x_{\mu\nu})^2=\int e^{iq\cdot y}d\rho(q)$ for the plaquettes $x_{\mu\nu}(y)$ of one orientation. Then $\rho=a\,\delta_0+g\,dq$ with $a\ge0$ and
\[ 0\le g(q)\le\frac1{(2\pi)^d}\,\frac{C}{\max_j\sin^2(q_j/2)}, \]
\[ C=\Big(1+\frac{\sqrt2}2\Big)\,C_\parallel(\beta),\qquad C_\parallel(\beta)=\frac12\Big[\frac{(1+N/\beta)^4-1}N+\frac4\beta\Big], \]
where $j$ runs over all $d$ directions.
\end{thm}

For $SU(2)$, $d=4$ and $\beta=2.2$ we have $C<14.80$; the constant of \cite{v1} for the directions of the plaquette is about $9\cdot10^9$ there. For large $\beta$, $C$ is about $6.83/\beta$. At weak coupling $1-x_p$ is of order $1/\beta$, so $g$ should be of order $1/\beta^2$. The next theorem shows this. As $\beta\to0$ our $C$ diverges, but there the classical argument of Dobrushin \cite{dob} bounds the density uniformly; so for each $G$ and $d$ one constant serves for all $\beta$, and we do not compute it here.

For $d=4$ and every finite set $A$ of $m$ sites Theorem \ref{main} gives
\[ 0\le\Var\Big(\frac1m\sum_{y\in A}x_{\mu\nu}(y)\Big)-a\le\frac{2\,C}{\sqrt m}. \]
Indeed, the difference is $\int|\varphi|^2g\,dq$ with $\varphi(q)=m^{-1}\sum_{y\in A}e^{iq\cdot y}$. We have $|\varphi|\le1$, $\int|\varphi|^2dq=(2\pi)^4/m$ and $\max_j\sin^2(q_j/2)\ge\pi^{-2}\max_jq_j^2$. The integral of $C\pi^2/\max_jq_j^2$ against $|\varphi|^2$ is largest if $|\varphi|^2$ is the indicator of the cube $\max_j|q_j|\le h$ with $h=\pi m^{-1/4}$, and then it gives $2Ch^2/\pi^2=2C/\sqrt m$. In \cite{v1} the factor was $11$.

\begin{thm}\label{order}
In Theorem \ref{main} one can also take $C=C_2/\beta^2$ for all $\beta\ge1$, with $C_2=57$ for $U(1)$ and $C_2=137$ for $SU(2)$, in every dimension $d\ge3$.
\end{thm}

The proof gives a second explicit constant for all $\beta>0$, in \eqref{ctwo}. It is smaller than the one of Theorem \ref{main} for $\beta\ge6.43$ if $G=U(1)$ and for $\beta\ge9.6$ if $G=SU(2)$. As $\beta\to\infty$ it is about $46.1/\beta^2$ and $76.8/\beta^2$.

\section{The chain of slices}\label{chain}
Let $K_\beta$ be the operator on $L^2(G)$ with kernel $e^{\beta u\cdot v}$. It is real, symmetric and positive, and none of its eigenvalues is zero. So its range is dense in $C(G)$, and a finite signed measure $\eta$ on $G$ with $\int e^{\beta a\cdot u}d\eta(a)=0$ for all $u$ vanishes. The same holds for finite tensor products.

Fix a direction, called $0$. Gauge-invariant local functions correspond, compatibly with translations, to local functions of the sequence $(u_t)_{t\in\Z}$ of configurations of the links orthogonal to $e_0$ in the slices $x_0=t$ that are invariant under gauge transformations independent of $t$: set the links of direction $0$ to one. So a gauge-invariant Gibbs state $\nu$ gives a unique state $\hat\nu$ of the sequences that is invariant under these transformations, and $\hat\nu$ is a Gibbs state of the chain with weights
\[ \prod_tW(u_t)\,K(u_t,u_{t+1}),\qquad W=\exp\Big(\beta\sum_px_p\Big),\quad K=\bigotimes_eK_\beta, \]
where $p$ runs over the plaquettes of the slice. If $\nu$ is \emph{periodic}, that is, invariant under the translations of a sublattice of finite index, so is $\hat\nu$. Let $w=W^{1/2}$ and $\mathcal T=wKw$, which is a positive operator on a finite slice.

\begin{lem}\label{swap}
Let $\nu$ be a gauge-invariant periodic Gibbs state. Then $(u_{-1},u_0,u_1)$ and $(u_1,u_0,u_{-1})$ have the same law under $\hat\nu$.
\end{lem}
\begin{proof}
Let $J$ and $R$ be disjoint finite sets of links of a slice such that $R$ contains the links that share a plaquette of the slice with $J$. Let $D(u,u';r)$ be a continuous real function of $u,u'\in G^J$ and $r\in G^R$ with $D(u,u';r)=-D(u',u;r)$. As an operator on $L^2(G^{J\cup R})$ it is real and antisymmetric, so $e^{\varepsilon D}$ is orthogonal, and $e^{\varepsilon D}=1+\varepsilon D+\varepsilon^2D_\varepsilon$ where $D_\varepsilon$ has a kernel in $J$ that is bounded uniformly for $|\varepsilon|\le1$.

Choose a multiple $m>3$ of the periods of $\nu$ so large that translates of $J\cup R$ by different elements of $m\Z^d$ in one slice are disjoint and no plaquette meets two of them. On a torus of the chain with sides divisible by $m$ let $V$ be the product of the translates of $e^{\varepsilon D}$ in one slice. The factors commute and $V$ is orthogonal. Since $\mathcal T\ge0$, H\"older's inequality for traces gives, if $n$ is the length of the chain,
\begin{equation}\label{trace}
\Tr\prod_{i=1}^{n/m}(V\mathcal T^m)\le\Tr\mathcal T^n .
\end{equation}
In the left side write out the kernels and integrate over the variables of $J$ in each copy, with all others fixed. The copies do not interact, so the quotient of the two sides is $\big\langle\prod_z(1+\varepsilon A_z+\varepsilon^2B_z)\big\rangle$ in the Gibbs measure of the torus of the chain, where $B_z$ is bounded uniformly, $\varepsilon$ is so small that $|\log(1+\varepsilon A_z+\varepsilon^2B_z)|\le\log2$, and $A_z$ is the translate of
\[ A=\frac1{\zeta}\iint K_J(a,u)\,w_J(u,r)\,D(u,u';r)\,w_J(u',r)\,K_J(u',b)\,du\,du', \]
\[ \zeta=\int K_J(a,u)W_J(u,r)K_J(u,b)\,du. \]
Here $a$ and $b$ are the links of $J$ in the slices $-1$ and $1$, $r$ is in the slice $0$, $K_J$ is the product of $K_\beta$ over $J$, and $W_J=w_J^2$ contains the plaquettes of the slice that meet $J$.

Compare the torus with a large box in it with boundary condition $\omega$. Removing the interactions across the boundary and the copies near it costs a factor $e^{\pm c|\partial|}$, where $|\partial|$ is the size of the boundary and $c$ does not depend on $\varepsilon$. In the box Jensen's inequality bounds the logarithm of the expectation of the product from below by the sum of the expectations of $\log(1+\varepsilon A_z+\varepsilon^2B_z)$. Average over $\omega$ with $\hat\nu$ and use that $\hat\nu$ is a Gibbs state with periods in $m\Z^d$. If $n'$ is the number of copies in the box, \eqref{trace} gives
\[ 0\ge n'\big(\varepsilon\,\hat\nu(A)-c\,\varepsilon^2\big)-c|\partial| . \]
Let the box grow, and then $\varepsilon\downarrow0$. So $\hat\nu(A)\le0$, and with $-D$ in place of $D$, $\hat\nu(A)=0$.

Let $\sigma$ be the law of $(a,b,r)$ under $\hat\nu$, multiplied by $1/\zeta$. Since $D$ was arbitrary, the density
\[ w_J(u,r)\,w_J(u',r)\iint K_J(a,u)\,K_J(b,u')\,\sigma(da,db,dr) \]
is symmetric in $u,u'$. We may divide by $w_J(u,r)w_J(u',r)>0$, and by the density of the range of $K_J\otimes K_J$ the measure $\sigma$ is symmetric in $a,b$. So is $\zeta$. Given $(a,b,r)$, the links of $J$ in the slice $0$ have the density $K_J(a,u)W_J(u,r)K_J(u,b)/\zeta$, which is also symmetric. So the law of these variables together does not change if $a$ and $b$ are exchanged. As $J$ and $R$ can be as large as we want, the claim follows.
\end{proof}

\begin{lem}\label{two}
Two Gibbs states of the chain that have the same law on two neighbouring slices are equal.
\end{lem}
\begin{proof}
Suppose that the law of the slices $s,\dots,t$ is known, $s<t$. For a finite set $J$ of links let $v$ be the links of $J$ in the slice $t$, $y$ all other links of the slices $s,\dots,t$, and $c$ the links of $J$ in the slice $t+1$. Since $s<t$, the links $u_{t-1}$ are part of $y$. The Gibbs property says that $(v,y,c)$ has the law
\[ \kappa(dy,dc)\,\zeta^{-1}K_J(u_{t-1},v)\,W_J(v,y)\,K_J(v,c)\,dv,\qquad \zeta=\int K_J(u_{t-1},v)W_J(v,y)K_J(v,c)\,dv, \]
where $\kappa$ is the law of $(y,c)$. The marginal in $(v,y)$ is known. Dividing it by $K_J(u_{t-1},v)W_J(v,y)>0$ we know $\int_cK_J(v,c)\zeta^{-1}\kappa(dy,dc)$ for every $v$, hence $\zeta^{-1}\kappa$, hence $\kappa$ and the law of $(v,y,c)$. As $J$ is arbitrary, the law of the slices $s,\dots,t+1$ is known. Go on in both directions.
\end{proof}

\begin{prop}\label{even}
A gauge-invariant periodic Gibbs state is invariant under the reflections $x_i\to2s-x_i$ for all $i$ and all $s\in\Z$, and under the translations in $2\Z^d$.
\end{prop}
\begin{proof}
Take $i$ as the direction $0$. By Lemma \ref{swap}, applied with the slice $s$ as origin, the state and its reflection have the same law on the slices $s$ and $s+1$. By Lemma \ref{two} they are equal. The reflections with $s=0$ and $s=1$ generate the translation by $2e_i$.
\end{proof}

\section{Tilted tori}
Fix $i\ne j$ and let $\theta=\theta^0_{ij}$ and $D(x)=x_i-x_j$. Let $\Lambda_M$ be $\Z^d$ modulo $M(e_i+e_j)$, $M(e_i-e_j)$ and $Me_k$ for $k\ne i,j$. On $\Lambda_M$ the function $D$ is defined modulo $2M$, and $\theta$ fixes the planes $D=0$ and $D=M$ point by point.

\begin{lem}\label{tilt}
The Wilson measure on $\Lambda_M$ is reflection positive for $\theta$ and the half $0\le D\le M$. So is its product with $h\cdot\theta h$, normalised, if $h>0$ is a bounded gauge-invariant function of the links in this half.
\end{lem}
\begin{proof}
A plaquette has corners strictly on both sides only if it has the directions $i,j$ and its base $y$ is in one of the two planes. Its holonomy is $P(\theta P)^{-1}$ with $P=U_i(y)U_j(y+e_i)$. The kernel $e^{\beta u\cdot v}$ is a sum with positive coefficients of terms $f(u)\overline{f(v)}$. All other plaquettes lie in one of the halves or in a plane, and the reflection exchanges the halves. Integrate the links in the two planes last; for fixed values of these the expectation of $\overline{\theta F}F$ is a sum of squares.
\end{proof}

This is well known; see \cite{biskup,boiko,yatesloop}. By translation the same holds for the planes $D=c$ and $D=c+M$. On an ordinary torus the second plane is not fixed point by point, and the argument fails.

\section{Proof of Theorem \ref{diag}}
It suffices to take $c=0$, by translation invariance. Let $\mathcal P$ be the set of gauge-invariant probability measures on the configurations that are reflection positive for $\theta$. It is convex and weakly compact. Suppose that $\nu\notin\mathcal P$. Then a continuous function separates $\nu$ from $\mathcal P$, and as all these measures are gauge invariant we may take it to be real and local and, after averaging over gauge transformations, gauge invariant:
\begin{equation}\label{sep}
\nu(F)>\sup_{\mu\in\mathcal P}\mu(F).
\end{equation}
Let $F'$ be the translate of $F$ by an even multiple of $e_i$ whose links lie in a strip $0<D<b$, where $b\ge4$ is a power of two. Then $\nu(F')=\nu(F)$.

\emph{Two patterns.} Let $h=\frac b2(e_i-e_j)$; the translation by $h$ raises $D$ by $b$ and does not change $x_i+x_j$. Let $\Gamma$ be generated by $h$, $l(e_i+e_j)$ and $le_k$, $k\ne i,j$, where $l\ge2$ is a power of two and larger than the size of the support of $F'$. So $\Gamma\subset2\Z^d$. Let $M$ be a large power of two. Then the periods of $\Lambda_M$ are in $\Gamma$, and the number $2M/b$ of strips is a power of two. Let $S$ be the sum of the translates of $F'$ by $\Gamma$, and let $S^*$ be the sum in which the first strip contains the same functions as in $S$ and the other strips contain their images under the reflections in the planes $D\in b\Z$. So in $S^*$ translates of $F'$ and of a reflection of $F'$ alternate. For $t>0$, on $\Lambda_M$,
\begin{equation}\label{chess}
\E\,e^{tS}\le\E\,e^{tS^*}.
\end{equation}
This is the chessboard estimate \cite{fils} for the planes $D\in b\Z$, which holds by Lemma \ref{tilt}: $e^{tS}$ is a product of one positive function for each strip, and its expectation is at most the product of their norms, where the norm of a function of one strip is the expectation of its reflected pattern to the power $b/(2M)$. In every other strip the function, brought to the first strip by reflections, is a reflection of the function of the first strip. Its pattern is the first pattern translated by $h$, so its norm is the same.

\emph{Lower bound.} Let $n_M$ be the number of copies. As in the proof of Lemma \ref{swap}, Jensen's inequality in a large box, the Gibbs property of $\nu$ and its invariance under $\Gamma$ give
\[ \log\E\,e^{tS}\ge t\,n_M\,\nu(F')-cM^{d-1}, \]
for $t\le1$, and $n_M$ is of the order $M^d$.

\emph{Upper bound.} The function $\varphi(t)=\log\E e^{tS^*}$ is convex and $\varphi(0)=0$, so $\varphi(t)\le t\varphi'(t)$. By the symmetries of the pattern $\varphi'(t)=n_M\,\E_{M,t}F'$, where $\E_{M,t}$ is the measure with the extra weight $e^{tS^*}$. Together,
\begin{equation}\label{lower}
\E_{M,t}F'\ge\nu(F')-\frac{c}{tM}.
\end{equation}

\emph{Limits.} Keep $t$ fixed and let $M\to\infty$ along a subsequence. The limit $\nu_t$ is a gauge-invariant Gibbs state for the action with the extra term, its periods do not depend on $t$, and by Lemma \ref{tilt} it is in $\mathcal P$, because $D=0$ is a boundary of a strip and so $e^{tS^*}$ has the form $h\cdot\theta h$. Now let $t\downarrow0$ along a subsequence. The limit $\nu_0$ is a gauge-invariant periodic Gibbs state \emph{for the Wilson action}, it is in $\mathcal P$, and $\nu_0(F')\ge\nu(F')$ by \eqref{lower}. By Proposition \ref{even} it is invariant under even translations. So $\nu_0(F)=\nu_0(F')\ge\nu(F')=\nu(F)$, against \eqref{sep}. \qed

\medskip
Proposition \ref{even} is what makes this work: the support of $F$ meets both sides of the plane, and the comparison sees only $F'$, which lies on one side. The proof also shows that every gauge-invariant periodic Gibbs state is reflection positive for $\theta^c_{ij}$ if $c$ is even.

\section{Proof of Theorem \ref{cone}}
Let $S=e^{ik_i}$ be the translation by $e_i$ on $\HH$. For $x_0\to-x_0$ and gauge-invariant functions, reflection positivity holds on every torus, also if the side is odd, because $\Tr(\Phi^*\Phi\,\mathcal T^m)\ge0$, and $0\le T\le1$ because $\mathcal T\ge0$.

Let $\theta$ exchange $x_0$ and $x_i$, and let $\HH_D$ be the Hilbert space that Theorem \ref{diag} gives for the functions of the half space $x_0\ge x_i$, with $\langle A,B\rangle=\nu(\overline{\theta A}\,B)$. Write $\tau_v$ for the translation by $v$ and let $X$ be $\tau_{e_0}$ on $\HH_D$. Since
\[ \nu(\overline{\theta A}\;\tau_{e_0}B)=\nu(\tau_{-e_0}\overline{\theta A}\;B)=\nu(\overline{\theta(\tau_{-e_i}A)}\;B), \]
the adjoint $X^*$ is $\tau_{-e_i}$. So $X^*X=\tau_{e_0-e_i}$ is symmetric, and as $\langle B,(X^*X)^nB\rangle$ is bounded in $n$ for bounded $B$, it is a contraction. The translation $U=\tau_{e_0+e_i}$ is unitary and commutes with $X$ and $X^*$, and $X=UX^*$. So the joint spectrum of the normal operators $X,U$ lies in the set of all $(z,u)\in\C^2$ with $|z|\le1$, $|u|=1$ and $z=u\bar z$. These are the points $z=re^{i\phi}$, $u=e^{2i\phi}$ with $0\le r\le1$ and $\phi\in\R$. Under the translations by $e_0$, $e_0+e_i$ and $e_0-e_i$,
\begin{equation}\label{dict}
T\leftrightarrow z,\qquad TS\leftrightarrow u,\qquad TS^{-1}\leftrightarrow|z|^2 .
\end{equation}

Let $g=1+T^2+TS+TS^{-1}-4T$. On $\HH$ it is the real function $1+\lambda^2+2\lambda\cos k_i-4\lambda$ with $\lambda=e^{-E}$. On $\HH_D$ it is, by \eqref{dict},
\begin{equation}\label{gd}
1+z^2+u+|z|^2-4z=2e^{i\phi}\big[(1+r^2)\cos\phi-2r\big].
\end{equation}
\emph{This is never a negative real number.} If it is real and not zero, then $e^{i\phi}=\pm1$, and the value is $2(1-r)^2$ or $2(1+r)^2$.

Let $Q\subset\C$ be the compact set of values of \eqref{gd}. It is symmetric under conjugation, and $(-\infty,0)$ lies in the unbounded component of its complement. Let $\delta>0$. By Runge's theorem there is a polynomial $p$ with $|p(-\delta)|>\sup_Q|p|$. Multiplying it by the polynomial with the conjugate coefficients, we may assume that $p$ is real and $p\ge0$ on $\R$.

Let $B$ be a bounded local gauge-invariant function of the links in $x_0\ge0$, and let $B'=\tau_{ae_0}B$ with $a$ so large that $B'$ depends on links in $x_0\ge x_i$ and its reflection $\vartheta B'$ under $x_0\to-x_0$ on links in $x_0\le x_i$. The translations by $e_0$ and $e_0\pm e_i$ preserve both $\{x_0\ge0\}$ and $\{x_0\ge x_i\}$. So for every $n$ the function $p(g)^nB'$, a combination of translates of $B'$, defines a vector of $\HH$ and one of $\HH_D$. If $m$ is the spectral measure of $B'$ in $\HH$,
\[ \int p(g)^n\,dm=\nu\big(\overline{\vartheta B'}\;p(g)^nB'\big)=\langle\theta\vartheta B',\,p(g)^nB'\rangle_{\HH_D}\le c\,\big(\sup_Q|p|\big)^n, \]
with $c$ independent of $n$. As $p(g)\ge0$ on the left and $p>\sup_Q|p|$ near $-\delta$, a neighbourhood of $\{g=-\delta\}$ has no mass for $m$. So $g\ge0$ holds $m$-almost everywhere. The spectral measure of $B'$ is $\lambda^{2a}$ times that of $B$, so the same is true for $B$, except perhaps at $\lambda=0$, where $g=1$. The vectors of the functions $B$ are dense in $\HH$. Hence $g\ge0$ on the joint spectrum, and for $\lambda>0$ this is $\cosh E+\cos k_i\ge2$. \qed

\medskip
The two-dimensional critical Ising model has $\cosh E+\cos k=2$, as Yates notes, so the constant $2$ is the best one for a statement about all models with these reflections.

\section{Proof of Theorem \ref{main}}\label{secmain}
Take as direction $0$ a direction outside the plane of the plaquette, which exists since $d\ge3$. Let $k$ be the other components of the momentum, let $\lambda=e^{-E}\in[0,1]$, and let $m$ be the joint spectral measure of $(\lambda,k)$ for one centred plaquette. For a combination $F$ of plaquettes of this orientation in one slice with coefficients $b$, \cite{v1} proves
\begin{equation}\label{par}
\E|F_0|^2-\E\,\overline{F_0}F_1\le C_\parallel(\beta)\sum|b|^2
\end{equation}
on every torus with sides at least $4$, where $F_1$ is $F$ translated by $e_0$. In the limit $\int|\hat b(k)|^2(1-\lambda)\,dm\le C_\parallel\sum|b|^2$. So the projection of $(1-\lambda)m$ to $k$ has a density of at most $(2\pi)^{1-d}C_\parallel$. In particular $k=0$ has no mass with $\lambda<1$. By Theorem \ref{cone}, $\lambda=1$ occurs only at $k=0$. This is the point mass.

For $\lambda<1$ the sum over the time separations gives the factor
\[ \frac{1-\lambda^2}{|1-\lambda e^{i\omega}|^2}=(1-\lambda)\,\frac{1+\lambda}{|1-\lambda e^{i\omega}|^2},\qquad |1-\lambda e^{i\omega}|^2=(1-\lambda)^2+4\lambda\sin^2(\omega/2)\ge(1+\lambda)^2\sin^2(\omega/2). \]
So the last quotient is at most $1/\sin^2(\omega/2)$. Let $s=\max_i|\sin(k_i/2)|>0$. The quotient is also at most $(1+\lambda)/(1-\lambda)^2$, which decreases in $E$. At the least value that Theorem \ref{cone} allows, $\sinh(E/2)=s$, it equals
\[ \frac{e^E+1}{4s^2}=\frac{1+(s+\sqrt{1+s^2})^2}{4s^2}\le\frac1{s^2}\Big(1+\frac{\sqrt2}2\Big). \]
So the density of $\rho$ off the point mass is at most $(2\pi)^{-d}C_\parallel(1+\frac{\sqrt2}2)/\max_j\sin^2(q_j/2)$. \qed

\section{Proof of Theorem \ref{order}}\label{secorder}
In \eqref{par} only the size of $C_\parallel$ matters, so it is enough to improve this inequality. The proof in \cite{v1} extends the plaquettes from the links in $G$ to links in $\R^N$ as multilinear functions. As Boiko \cite{boiko} notes for a similar estimate, every polynomial extension is allowed. We use another one.

\emph{Step 1: $\E(1-x_p^2)\le(N-1)/\beta$.} Consider a torus and take the time direction in the plane of $p$. With the time links set to one, $x_p=u_e\cdot v_e$ for a link $e$ in two neighbouring slices $u,v$. If $\Delta_e$ is the Laplace--Beltrami operator, then
\[ -\Delta_e\,e^{\beta u_e\cdot v_e}=\beta\,Y_p\,e^{\beta u_e\cdot v_e},\qquad Y_p=(N-1)x_p-\beta(1-x_p^2). \]
The operator $-\Delta_e$ is nonnegative and commutes with $K$, so $w(-\Delta_e)Kw\ge0$. If $n$ is the length of the torus, $\beta\,\E Y_p$ is the quotient of $\Tr\big(w(-\Delta_e)Kw\,\mathcal T^{n-1}\big)$ and $\Tr\mathcal T^n$, each with the projection to gauge-invariant functions, which commutes with all these operators. The trace of a product of two nonnegative operators is nonnegative. So $\E Y_p\ge0$, that is, $\beta\,\E(1-x_p^2)\le(N-1)\,\E x_p\le N-1$.

\emph{Step 2: the extension.} Let time be a direction outside the plane of the plaquettes. For $u\in\R^N$ let
\[ h(u)=\tfrac12u\,(3-|u|^2). \]
If $|u|=1$ then $h(u)=u$, and the derivative of $h$ at $u$ in the direction $u$ is zero. Let $\tilde x_p$ be the multilinear extension of $x_p$, composed with $h$ in each of its four links. It is a polynomial that agrees with $x_p$ on the group. For $F=\sum_pb_p\tilde x_p$ over the plaquettes of the orientation in one slice, the proof of \eqref{par} in \cite{v1}, which holds for every polynomial, gives
\begin{equation}\label{gram}
2\big(\E|F_0|^2-\E\,\overline{F_0}F_1\big)\le\sum_{\alpha\ne0}\frac{\beta^{-|\alpha|}}{\alpha!}\,\E|\partial^\alpha F|^2 .
\end{equation}
A link lies in two plaquettes of the orientation in the slice, and two different links lie together in at most one. So for a multi-index $\alpha$ in one link at most two terms of $\partial^\alpha F$ are not zero, and for the other $\alpha$ at most one. Hence the right side is at most $\sum_p|b_p|^2\,\E(R_p+S_p)$, where
\[ R_p=\sum_{\alpha\ne0}\frac{\beta^{-|\alpha|}}{\alpha!}|\partial^\alpha\tilde x_p|^2 \]
and $S_p$ is the part of this sum with $\alpha$ in one link.

\emph{Step 3: the sum.} The derivatives of $h$ at a point with $|u|=1$ are
\[ \partial_ch_a=\delta_{ac}-u_au_c,\qquad \partial_c\partial_dh_a=-(u_a\delta_{cd}+u_c\delta_{ad}+u_d\delta_{ac}), \]
\[ \partial_c\partial_d\partial_eh_a=-(\delta_{ac}\delta_{de}+\delta_{ad}\delta_{ce}+\delta_{ae}\delta_{cd}), \]
and the higher ones are zero. Hence
\[ \sum_\alpha\frac{\beta^{-|\alpha|}}{\alpha!}\,\partial^\alpha h_a\,\partial^\alpha h_b=A\,u_au_b+B\,\delta_{ab}, \]
\[ A=1-\frac1\beta+\frac{N+6}{2\beta^2},\qquad B=\frac1\beta+\frac1{\beta^2}+\frac{N+2}{2\beta^3}. \]
As a function of one link, with unit vectors in the others, the multilinear $x_p$ is the scalar product with a unit vector. So if we sum its square over an orthonormal basis in $j\ge1$ of the links, we get $N^{j-1}$, and therefore
\[ x_p^2+R_p=A^4x_p^2+\frac{(A+NB)^4-A^4}N,\qquad S_p=4\big[(A-1)x_p^2+B\big]. \]
Since $A>0$ and $1-A\le1/\beta$, we have $5-4A-A^4=4(1-A)+(1-A^4)\le8(1-A)\le8/\beta$. With $x_p^2=1-(1-x_p^2)$ and Step 1,
\[ \tfrac12\,\E(R_p+S_p)\le\frac4\beta\,\E(1-x_p^2)+\tfrac12e(\beta)\le C_\parallel'(\beta), \]
\begin{equation}\label{ctwo}
C_\parallel'(\beta)=\frac{4(N-1)}{\beta^2}+\tfrac12e(\beta),\qquad e(\beta)=A^4+4A-5+\frac{(A+NB)^4-A^4}N+4B .
\end{equation}

\emph{End.} So \eqref{par} holds with $C_\parallel'$ in place of $C_\parallel$, and the rest of Section \ref{secmain} does not change. Theorem \ref{main} holds with $C=(1+\frac{\sqrt2}2)C_\parallel'(\beta)$. In $C_\parallel'$ the terms of order $1$ and $1/\beta$ cancel. For $N=2$ and $N=4$ the function $\beta^2C_\parallel'(\beta)$ is a polynomial in $1/\beta$ whose coefficients are all nonnegative, with constant term $9(N+1)$; so it decreases in $\beta$. On the other hand $\beta^2C_\parallel(\beta)=4\beta+3N+2N^2/\beta+N^3/(2\beta^2)$ is convex, so on an interval it is largest at an end. Use $C_\parallel$ for $1\le\beta\le\beta_0$ and $C'_\parallel$ for $\beta\ge\beta_0$, with $\beta_0=6.43$ for $U(1)$ and $\beta_0=9.6$ for $SU(2)$. The values of $(1+\frac{\sqrt2}2)\beta^2C_\parallel$ at $1$ and $\beta_0$ are at most $37.6$ and $56.5$ for $U(1)$, and $136.6$ and $92.4$ for $SU(2)$, and $C'_\parallel\le C_\parallel$ at $\beta_0$. \qed

\section{What the bound does not give}
Theorems \ref{main} and \ref{order} are empty at $q=0$. They allow a density that grows like $|q|^{-2}$ at small $q$, so they do not control correlations at large distance, and they give no mass gap. Theorem \ref{cone} gives $E>0$ only at nonzero momentum. The bounds are in lattice units and say nothing about a continuum limit. We do not know whether the constants of \cite{v1} can be improved in the same way on finite tori with $d\ge4$.

\section{Earlier work}\label{earlier}
Diagonal reflections were used by Fr\"ohlich, Israel, Lieb and Simon \cite{fils} and are discussed by Biskup \cite{biskup}. Infrared bounds from reflection positivity are due to Fr\"ohlich, Simon and Spencer \cite{fss}. Borgs and Seiler \cite{bs} used the transfer matrix in a spatial direction for Polyakov loops, the method on which \eqref{par} rests.

Diagonal reflection positivity of the Wilson action is also used in the numerical bootstrap. Kazakov and Zheng impose it, for $N=\infty$ \cite{kz1} and for $SU(2)$ in dimensions two to four \cite{kz2}, to bound averages of Wilson loops; Li and Zhou \cite{lz} describe the same reflections for $U(1)$. The argument in Section 3.2 of \cite{kz2} is the expansion of the weights of the plaquettes that meet one reflection plane, as in Lemma \ref{tilt}. We did not find there a discussion of the second plane of a torus or of the infinite-volume states that have the property. For limits of tori this is answered by \cite{sa,salp} for $SU(2)$ in dimensions three and four, and by Theorem \ref{diag} for $U(1)$ and $SU(2)$ in all $d\ge3$. Neither covers other groups or $N=\infty$.

\textbf{Sussman and Alp\"oge \cite{sa,salp,sacone}.} Their repository contains manuscripts that are written largely by a language model and that they call tentative. For $SU(2)$ and $d=3$, \cite{sa} proves Theorems \ref{diag} and \ref{cone} (its Propositions IV-54-17 and IV-30-32). For $SU(2)$ and $d=4$, \cite{salp}, dated 9 November 2026, proves reflection positivity in all coordinate and diagonal planes for every periodic Gibbs state at every $\beta\ge0$ (the theorem ``All admissible mirrors''), and \cite{sacone} derives $\cosh E+\cos k_i\ge2$ from it. Every limit $\nu$ is such a state. So for $SU(2)$ and $d=3,4$ Theorems \ref{diag} and \ref{cone} are theirs, and their first statement is more general than ours. The plan of our proof of Theorem \ref{diag} is also theirs: the exchange of slices, the fact that two slices determine the state, tilted tori, the comparison of pressures and the separation. What we add to these two theorems is the group $U(1)$, the dimensions $d\ge5$ for $SU(2)$, another proof of Theorem \ref{cone}, and the proofs in Lean. For $SU(2)$ and $d=3,4$ Theorem \ref{main} follows from their results and \eqref{par}, which is from \cite{v1}, by the short argument of Section \ref{secmain}. We searched the text of their manuscripts for a bound of the form of Theorem \ref{main} or \ref{order} and did not find one; we read \cite{salp} in full and only parts of the others, which are very long.

\textbf{Goldstein and Guevara \cite{gg}} proved in November 2026, for the abelian Higgs model with the Villain action in three dimensions, that limits of the states on cubic tori are reflection positive in the diagonal planes, along sequences of sides that double (their Theorem 14.3). The plan is the same: a tilted torus with walls, a perturbed law, convexity, a bound for the surface term, and a rigidity theorem which says that a periodic Gibbs state with certain moment bounds is invariant under even translations (Theorem 13.1). Its proof also shows that two neighbouring layers determine the state (Theorem 13.30) and that the state is invariant under reflections. The statement for the Wilson action, and for $d\ge4$, is not there. We read the statements and parts of the proofs, not all of Sections 13 and 14. So two groups of authors had the plan of our proof of Theorem \ref{diag} before us.

\textbf{Yates \cite{yatesloop}} proved Theorem \ref{cone} for $SU(2)$ and $d=3$ for states that are reflection positive in diagonal planes. He remarks that his argument applies to every translation-invariant lattice model with a positive transfer matrix and this property. He also shows the property for limits of tilted tori, and explains why the argument does not apply to cubes. We read his paper in extracted text. Our proof of Theorem \ref{cone} is, as far as we can tell from it, a different one.

\textbf{Boiko \cite{boiko}} proved, a month before \cite{v1}, momentum-space bounds for functions of one plaquette, for $SU(2)$, $d=4$ and $\beta\ge1$. For $Y=3x_p-\beta(1-x_p^2)$ his constant does not depend on $\beta$ in any direction. For the remainder $\beta r$ it is of order $1/\beta^2$ in the directions outside the plaquette, and it grows exponentially in those of the plaquette, and so does what follows for $x_p$ there. The function $Y$ in Section \ref{secorder} is his. In his setting a bound of the form of Theorem \ref{order} would follow from his bounds and Theorem \ref{cone}, for tori with even sides. He also notes that his Gaussian estimate, which is of the same kind as \eqref{gram}, holds for every polynomial extension of the function; our proof consists in using this freedom, with an extension that has no radial derivative. It uses neither his bounds nor his decomposition of the plaquette, only that the mean of $Y$ is nonnegative. It covers $U(1)$, all $d\ge3$ and all tori. For a state built on cylinders he has reflection positivity in one family of diagonal planes, and he writes that the extension of a corollary that uses it to limits of periodic cubes would need a separate argument. That positivity holds for all limits of tori by \cite{salp}, and by Theorem \ref{diag}. We did not check which of his other statements follow.

\textbf{Tanaka \cite{tanaka}} proves, for $SU(N)$, $d=4$ and large $\beta$, lower bounds for the covariance of two plaquettes that are separated along a direction outside their plane, for limits of tori with one even side. This is a bound in the opposite direction. We found no upper bound of the form of Theorem \ref{main} or \ref{order} in the parts we read.

Theorem \ref{main} also sharpens, in infinite volume, Theorem 1 and Corollary 4 of our note \cite{v1}. A remark in our note \cite{v3} has the argument of Section 6 with diagonal reflection positivity as an assumption. We searched on 27 and 28 December 2026 in general and academic web search, Zenodo, arXiv and the Hexagon catalogue and did not find Theorem \ref{main} or \ref{order}, or Theorem \ref{diag} for $U(1)$ or for $d\ge5$. That we did not find them does not prove that they are new.

\section{Computer checks}
The programs in \texttt{anc} (\texttt{diagonal\_4d.py} and \texttt{orden\_beta2\_corto.py}) test single steps in small cases. The factorisation \eqref{gd} holds up to rounding and has no negative real value on a grid; with $4.2$ in place of $4$ negative values appear. For $\delta=2,1,0.5$ a polynomial with value $1$ at $-\delta$ and maximum $0.001$, $0.004$, $0.13$ on $Q$ is computed. Inequality \eqref{trace} for random positive matrices holds in $400$ cases, and fails in $343$ of $400$ if $D$ is symmetric. On a tilted torus of $8$ sites the Ising model satisfies \eqref{chess} for $1500$ random functions, and its diagonal form is positive. For Section \ref{secorder}, the formulas for the sum over $\alpha$ and for $x_p^2+R_p$ agree with a direct computation up to rounding, and \eqref{gram} for one plaquette, with a positive definite extra weight, holds in $12$ cases for $N=2$ and $N=4$ (\texttt{anc/orden\_beta2\_corto.py}). These are tests of formulas, not a proof.

\end{document}